\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{lemma}{Lemma}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\PL}{\mathrm{PL}}
\newcommand{\EX}{\mathrm{SQ}}
\newcommand{\Tr}{T_{\mathrm{true}}}
\newcommand{\Gr}{T_{\mathrm{group}}}
\newcommand{\Ot}{T_{\mathrm{other}}}

\newcommand{\spl}[2]{#1\mid #2}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\gitpkg}[3]{\href{https://github.com/vltanh/phylogenetics-open-questions/tree/#1/answers/packages/#2}{#3}}

\hypersetup{
  pdftitle={Inconsistency of ASTRAL-Pro with correct rooting and tagging},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={The consistency conjecture of Parsons, Liu, Dua, Markin and Molloy},
  pdfkeywords={Species tree, ASTRAL-Pro, DLCoal, gene duplication, coalescent, quartet}
}
\title[Inconsistency of ASTRAL-Pro]{Inconsistency of ASTRAL-Pro\\with correct rooting and tagging}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Parsons et al.\ conjectured that ASTRAL-Pro consistently
recovers the unrooted species tree under duplication, loss and
coalescence when every gene tree has the correct root and
duplication tags. We give a six-species counterexample with
constant population size. With probability one, the same
wrong tree uniquely maximizes the score for all sufficiently
large samples of independent gene families.

The true tree has a pair of sister species on each side of
its central edge. When a quartet includes one member of
each pair, either omitted sister can disqualify a vote.
Counting ancestral genealogies shows that these exclusions
favor putting both pairs on the same side.

As an extension, we give a sharp general recovery bound.
For fixed rates and number of species, there is a constant
$C$ that guarantees recovery on every binary tree of sufficiently small
height $H$ with unrooted internal edges of length at least
$C H^2$. In our example the preferred split changes exactly
once at this scale.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

A species can carry several copies of a gene. Pick one copy
from each of four species and read off their unrooted tree.
A different choice of copies can give a different split of
the same four species. Which of these votes should count
towards the species tree?

ASTRAL-Pro uses the root of the gene tree and a tag at each
fork to decide which votes to discard and which to count
together. Even if we knew the gene trees, their roots and all
the tags exactly, would the votes identify the species tree
as we sampled more independent gene families?

Zhang, Scornavacca, Molloy and Mirarab raised the consistency
question in 2020~\cite[p.~3300]{Z} for DLCoal, the model of
gene duplication, loss and coalescence of Rasmussen and
Kellis~\cite{RK}. In their 2026 preprint, Parsons, Liu, Dua,
Markin and Molloy~\cite[Conjecture~1]{P} conjectured that
with these exact inputs an optimal solution consistently
estimates the unrooted species tree topology. An optimal
solution maximizes the sum of the family scores over all
binary species trees. We take the families to be independent
draws from the same model, with the tree and rates fixed.
Parsons et al.~\cite[p.~7, lines 151--157]{P} analyze the rule
that counts each accepted choice separately. We treat this
rule and the original per-locus score.

Two copies are paralogs if their ancestral lineages diverged
at a gene duplication. A single pair of paralogs on opposite
sides of a gene-tree fork requires a duplication tag there
\cite[Definition~1]{P}. One of the copies can belong to a
species outside the quartet being scored.

\subsection{The answer}

The score can select the wrong tree even if all populations
have the same size. In Figure~\ref{fig:tree} the true tree
has a pair of sister species on each side of its central edge.
The winning tree keeps both pairs intact but puts them on
the same side.

Consider four blocks of species
\[
 A=\{a,a'\},\qquad B=\{b\},\qquad C=\{c,c'\},\qquad D=\{d\}.
\]
Each two-species block forms a cherry. In the rooted species
tree $((A,B),(C,D))$ let the two edges out of the root have
length $s$. Give each block a branch of length $t$, then split
the cherries and run all terminal lineages for a further $t^3$.
Thus the pendant edges to $b$ and $d$ have length $t+t^3$.
All tips have depth $H=s+t+t^3$. Write $\Tr,\Gr,\Ot$ for
the unrooted trees keeping the cherries. Their respective
splits on the blocks are
\[
 \spl{AB}{CD},\qquad \spl{AC}{BD},\qquad \spl{AD}{BC}.
\]
Thus $\Tr$ is the true tree and $\Gr$ groups the cherries.
For example, on the quartet $a,b,c,d$, a copy from $a'$ or
$c'$ can change whether a vote is counted. The two omitted
sisters together bias the score towards $\spl{ac}{bd}$.

\begin{mainanswer}
Take a common pair coalescence rate $\kappa>0$, a duplication rate
$\lambda>0$ and a loss rate $\mu\ge0$. For every sufficiently
small fixed $t>0$ set $s=2t^3$. Under DLCoal with the true roots
and correct tags, the unique maximizer of the expected ASTRAL-Pro
per-locus score is $\Gr$. Almost surely, for all sufficiently
large samples of independent families, $\Gr$ is the unique
empirical maximizer. Both conclusions hold also if each accepted
choice of copies is counted separately.
\end{mainanswer}

Fix one such $t$ before drawing any families. The probability
that the true tree is among the maximizers tends to zero
as the sample grows. This disproves Conjecture~1 on a fixed
binary tree with positive branch lengths and contemporaneous
tips. The failure concerns the score itself. A program that
infers roots and tags or restricts the search to a subset of
trees can have a different optimum.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(410,130)
\small
\linethickness{.7pt}
\put(6,37){\line(0,1){56}}
\put(6,93){\line(1,0){44}}
\put(6,37){\line(1,0){44}}
\put(50,77){\line(0,1){32}}
\put(50,21){\line(0,1){32}}
\put(50,109){\line(1,0){97}}
\put(50,77){\line(1,0){134}}
\put(50,53){\line(1,0){97}}
\put(50,21){\line(1,0){134}}
\multiput(147,44)(0,56){2}{\line(0,1){18}}
\multiput(147,44)(0,56){2}{\line(1,0){37}}
\multiput(147,62)(0,56){2}{\line(1,0){37}}
\put(189,118){\makebox(0,0)[l]{$a$}}
\put(189,100){\makebox(0,0)[l]{$a'$}}
\put(189,77){\makebox(0,0)[l]{$b$}}
\put(189,62){\makebox(0,0)[l]{$c$}}
\put(189,44){\makebox(0,0)[l]{$c'$}}
\put(189,21){\makebox(0,0)[l]{$d$}}
\put(6,65){\circle*{3.2}}
\put(28,101){\makebox(0,0){$s$}}
\put(28,45){\makebox(0,0){$s$}}
\put(99,117){\makebox(0,0){$t$}}
\put(99,61){\makebox(0,0){$t$}}
\put(117,85){\makebox(0,0){$t+t^3$}}
\put(117,29){\makebox(0,0){$t+t^3$}}
\put(165,109){\makebox(0,0){$t^3$}}
\put(165,53){\makebox(0,0){$t^3$}}
\put(101,3){\makebox(0,0){Species tree}}
\put(268,38){\line(0,1){54}}
\multiput(238,38)(0,54){2}{\line(1,0){30}}
\multiput(238,29)(0,54){2}{\line(0,1){18}}
\multiput(226,29)(0,54){2}{\line(1,0){12}}
\multiput(226,47)(0,54){2}{\line(1,0){12}}
\put(221,101){\makebox(0,0)[r]{$a$}}
\put(221,83){\makebox(0,0)[r]{$a'$}}
\put(221,47){\makebox(0,0)[r]{$c$}}
\put(221,29){\makebox(0,0)[r]{$c'$}}
\put(268,65){\line(1,0){91}}
\put(359,38){\line(0,1){54}}
\multiput(359,38)(0,54){2}{\line(1,0){30}}
\put(394,92){\makebox(0,0)[l]{$b$}}
\put(394,38){\makebox(0,0)[l]{$d$}}
\put(311,76){\makebox(0,0){$\spl{AC}{BD}$}}
\put(311,3){\makebox(0,0){Selected tree $\Gr$}}
\end{picture}
\caption{Left, the species tree with split $\spl{AB}{CD}$.
Right, the unrooted optimum $\spl{AC}{BD}$ for $s=2t^3$ and
small $t$. The drawing exaggerates the short branches.}\label{fig:tree}
\end{figure}

\subsection{Extensions}

How short must the central edge be for the bias to prevail?
Its length in the counterexample is $2s=4t^3$, whereas the
height of the tree is of order $t$. The first extension
gives a sufficient edge length for recovery on any tree shape.
The second locates the change of winner in Figure~\ref{fig:tree}.

The two ways of counting votes in the main theorem give
different critical lengths. The per-locus rule $\PL$ of
Zhang et al.~\cite{Z,ZC} counts each equivalence class of
accepted choices once. The rule $\EX$ counts each accepted
choice separately.

For a rooted binary tree let $H$ be the greatest root-to-tip
duration. The tips may have different depths. Suppress the
root, adding the durations of its incident edges, and let
$\ell$ be the shortest internal edge length in the resulting
unrooted tree. Keep all durations positive and use the true
roots and tags. Each species branch has a fixed pair
coalescence rate in $[\kappa_-,\kappa_+]$, where
$0<\kappa_-\le\kappa_+<\infty$.

\begin{extension}[Quadratic recovery]\label{thm:global}
Fix $n\ge4$, the rate bounds, and $\lambda,\mu\ge0$.
There is a constant $C$ such that, for every rooted binary
species tree on $n$ species with sufficiently small $H$ and
$\ell\ge C H^2$, both rules recover the unrooted topology.
Every true quartet strictly beats both alternatives in expectation.
In particular the true topology is almost surely the unique
maximizer for all sufficiently large samples.
\end{extension}

Can the exponent in Theorem~\ref{thm:global} be improved?
Return to Figure~\ref{fig:tree} and lengthen the two branches
out of the root together, keeping $t$ fixed. The critical
value of $s$ depends on the rule $r$ through the following
constants, computed from the ancestral genealogies in
Section~\ref{sec:main}.
\[
\begin{array}{c|cc}
 r&\Delta_r&\beta_{3,r}\\ \hline
 \PL&31/132300&1/5\\
 \EX&1/1764&209/540
\end{array}
\qquad
 U_r=\frac{\lambda^2\Delta_r}{2(\kappa+\lambda\beta_{3,r})}.
\]

\begin{extension}[Exact transition]\label{thm:phase}
Fix the rates of the main theorem. For every sufficiently
small $t>0$ and each rule $r$ there is a unique $s_r(t)\in(0,t)$
with the following properties on the interval $0<s\le t$.
\begin{itemize}
\item For $s<s_r(t)$ the unique population optimum is $\Gr$.
For $s>s_r(t)$ it is $\Tr$. In both cases the same tree is
almost surely the unique empirical optimum eventually.
\item At $s=s_r(t)$ exactly $\Tr$ and $\Gr$ maximize the
population score. Almost surely all empirical optimizers
eventually lie in this pair. Each tree is uniquely optimal
with limiting probability $1/2$.
\end{itemize}
The critical lengths satisfy
\[
 s_r(t)\sim U_r t^2,\qquad 0<s_{\PL}(t)<s_{\EX}(t).
\]
\end{extension}

Thus the same species tree can distinguish the rules.
Choose $s=u t^2$ with $U_{\PL}<u<U_{\EX}$. For all sufficiently
small $t$ the per-locus rule recovers the tree and the other
rule fails. With $0<u<U_{\PL}$ both fail, although
$\ell=2s\sim2uH^2$. No lower bound of order $o(H^2)$ can
therefore guarantee recovery in Theorem~\ref{thm:global}.
This proves sharpness in order and leaves the optimal
constant open. At $s=U_rt^2$ the asymptotic equivalent for
$s_r(t)$ alone does not decide the winner.

\subsection{Prior work}

With gene duplication and loss alone, Zhang et al.\
\cite[Theorem~2]{Z} proved consistency of the per-locus score
given correct roots and tags. With incomplete lineage sorting
as well, Markin and Eulenstein~\cite[Theorem~5.1]{ME} and
Hill, Legried and Roch~\cite[Theorem~4]{HLR} proved consistency
of exact ASTRAL-multi, which counts all choices of copies.
A proof for that score must be reconsidered when tags decide
which choices survive. Parsons et al.~\cite[lines 300--304]{P}
pointed out that permuting ancestral lineages can change a
duplication tag and hence the set of accepted choices.

Vu-Le~\cite[\S\S1--3]{V} gave four-species
counterexamples using unequal terminal population sizes and
compared the two rules at small duplication rates. The
calculation below with no omitted sisters comes from that
work. At a common population size the asymmetry in our example
comes from the omitted sisters. The duplication rate stays
fixed as the tree shrinks. The positive results for small
duplication rates on a fixed tree and the analyses of parsimony
rooting and tagging~\cite[\S2 and \S4, respectively]{V2} concern different regimes or
different estimators.

\subsection{Proof strategy}

On a quartet with one representative from each block, the
short central edge gives the true split an advantage of
order $t^3$ in the absence of duplication and loss. A single
duplication on one of the four branches of length $t$ leaves
the other three representatives interchangeable in the
ancestral population, provided there is no ordinary merger
on the two branches out of the root. With duplications in
distinct blocks, this symmetry can fail.

The comparison depends on which blocks have sisters outside
the quartet. Add the contributions from births in $A,C$ and from births
in $B,D$. Their sum exceeds the corresponding sum for
$A,B$ and $C,D$, the pairs supporting the true split. An exact count gives
the sign of this difference. Its order is $t^2$, large
enough to decide the central split. Quartets containing a
complete cherry still favor the true cherry by order $t$.

On a general tree, a duplication can affect several of the
four representatives at once. Section~\ref{sec:global}
pairs discordant votes with concordant ones in the ancestral
population and treats the descendants of the new copy
separately. This rules out an adverse term of first order
in $H$. To locate the transition, Section~\ref{sec:phase}
couples the genealogies before and after lengthening the
root branches. The coupling controls changes in the score
even over intervals much shorter than the critical length.

\section{Proof of the main theorem}\label{sec:main}

It suffices to show that the quartet displayed by $\Gr$
has strictly greater expected weight than either rival on
every set of four species. We must count votes in the full
gene tree. Restricting to four species before tagging can
erase the very pair of paralogs that disqualifies a vote.

\subsection{Genealogies and votes}

We use DLCoal as in~\cite[pp.~5--6]{P},
\cite[p.~4683]{HLR} and~\cite[Methods]{RK}.
One locus starts at the species root. Each locus splits at a
speciation, duplicates at rate $\lambda$ and is lost at rate
$\mu$. A duplication gives a mother and a daughter. After
pruning losses, sample one gene copy at each surviving locus
leaf. Backwards along each locus branch, each unordered pair
of lineages merges at the pair rate of that branch.
Above the root, mergers continue until one lineage remains.

A daughter locus starts with a single copy. Cut the locus tree into
the mother part and the parts below daughter edges, assigning
each daughter edge to the part below it. Sample the genealogy
in each daughter part conditional on completion by the top of
its edge. A completed daughter enters its parent part as one
lineage. The mother part uses the ordinary coalescent.
Conditional on the locus tree this is the independent
decomposition of~\cite[p.~763]{RK}. Equivalently the
completion requirement on a daughter concerns its entire
genealogy. Even a very short daughter edge can bring a whole
clade into the parent as one lineage.

Two leaves are \emph{paralogs} when their most recent common
ancestor (MRCA) in the locus tree is a duplication. Tag a fork
in the gene tree as a duplication if a paralog pair crosses it,
and as a speciation otherwise. Fix a set $Q$ of four species,
called the focal species. A \emph{choice} selects a mark, one
gene copy, from each of them. It supplies a speciation quartet
if every triple of marks has a speciation MRCA in the full
gene tree. In the balanced restriction only the root of the
restriction is tested. In the pectinate restriction the root
and the ingroup triple MRCA are tested. The lower of the
tested vertices, or the sole one in the balanced case, is the
\emph{anchor LCA}. This is the common ancestor of the two
branch points of the unrooted quartet.

For an unrooted split $q$ on $Q$, let $W_r(q)$ be its weight
in one family. Rule $\EX$ counts all its accepted choices.
Rule $\PL$ counts distinct anchor LCAs among these choices.
Classes are formed separately in each family and on each $Q$.
These are the per-locus classes of~\cite[Definitions~2--6,
Proposition~1]{Z}, with the corrected speciation
condition~\cite{ZC}. A missing focal species gives weight
zero. The score of a species tree $T$ in the family is
\[
 L_r(T)=\sum_{\abs Q=4}W_r(T|_Q),
\]
where restriction suppresses vertices of degree two. Empty
families may be retained with zero scores. Conditioning on a
nonempty family rescales all population margins by the same
positive factor and preserves the conclusions, including
the centered comparison at a tie.

\subsection{Counting at a fork}

At a speciation fork $v$, form the sets $L,R$ of focal
species in its two child subtrees. Let $E$ contain the focal
species in sibling subtrees along the path above $v$, taking
a sibling only at a speciation ancestor. These sets are
pairwise disjoint. Indeed two copies from one species are
paralogs, and any two different cells are separated by a
speciation. The same reasoning gives disjointness across
the separate siblings forming $E$.

For clarity we give the counting rule behind the calculation
(cf.~\cite[Lemma~2]{Z}). A vote anchored at $v$ is possible
precisely for
\begin{equation}\label{eq:cells}
 (\abs L,\abs R,\abs E)=(2,2,0),\ (2,1,1)
 \quad\text{or}\quad(1,2,1).
\end{equation}
Indeed a balanced restriction needs two marks on either
side. A pectinate restriction needs an ingroup triple split
two to one and an exterior mark joining at a speciation.
Disjointness forces the stated sizes. Conversely choosing
one copy of each species in its cell passes all tests.
The pair in a two-species cell determines the unrooted split.
Count once at $v$ for $\PL$. For $\EX$ multiply the four
multiplicities within their respective cells. A duplication
fork gives no vote of its own. Its descendants can still
supply votes.

\subsection{The finite ancestral calculation}

Take one focal species from each block, and call them
$x,y,z,w$. Suppose the only locus events are duplications
on the distinct long branches carrying $x$ and $y$, one on
each branch. There are no ordinary mergers below the root.
Each of the two mothers contributes one lineage for its
marked species and, if the block is a cherry, one for the
other species. The corresponding daughter carries the
marked copy and any sister copy together. Write $i,j\in
\{0,1\}$ for the indicators of the two cherries. At the root
retain
\[
 M_x,D_x,M_y,D_y,z,w,
 \qquad M_{x'}\ \text{if }i=1,\qquad M_{y'}\ \text{if }j=1.
\]
Here $M,D$ denote mother and daughter lineages. A fork is tagged
as a duplication exactly when its two child subtrees
separate $D_x$ from $M_x$ or $M_{x'}$, or likewise for $y$. In particular $D_x$ and $M_{x'}$ can trigger the tag
even if no selected pair across the fork consists of paralogs. There is no anchor inside a daughter carrying
only one focal species.

Here is a single veto in isolation. Duplicate the block of
$x,x'$ and consider the ancestral genealogy
\[
 \bigl( \bigl( \bigl((D_x,y),(M_{x'},z)\bigr),w\bigr),M_x\bigr).
\]
Choose $x$ in the daughter, together with $y,z,w$.
The MRCA of the first three marks separates $D_x$ from
$M_{x'}$. Its duplication tag rejects the choice. If both
copies of $x'$ were deleted before tagging, the retained
mother $M_x$ would be above the tested vertices and the same
choice would pass. This is why an unchosen species matters.

For the common-daughter rows of the table, suppose the
only locus event is a duplication and there are again no
ordinary mergers below the root. This duplication
precedes the split of the species $x,y$ and has
$m=2$ or $3$ descendants in total, with exactly $x,y$ focal.
Retain their common daughter, both marked mothers, $z,w$ and
the remaining mother if $m=3$. The daughter conflicts with
every mother in the duplicated clade. It carries two focal
species and so still has no internal anchor.

In both calculations other unmarked lineages are neutral.
Deleting them leaves the genealogy of the retained lineages
Kingman distributed~\cite{K}. To see this, keep track of
lineages carrying retained descendants. Until the next
merger between two of them, each such pair continues to
merge at the same rate, irrespective of mergers with
unmarked lineages. Forks suppressed by the deletion cannot
be tested triple MRCAs, and the removed leaves participate
in no paralog pair. This argument applies to the ordinary
ancestral population. Pruning an arbitrary unmarked leaf
before assigning tags need not preserve the votes.

\begin{table}[t]
\centering
\caption{Exact totals over ranked ancestral histories. The
columns headed $xy$ count $\spl{xy}{zw}$. Each column headed
$xz$ gives the total for \emph{each} of the other two
resolutions, by exchange of $z$ and $w$.}\label{tab:counts}
\smallskip
\begin{tabular}{lrrrrr}
\toprule
& &\multicolumn{2}{c}{Per locus ($\PL$)}&\multicolumn{2}{c}{Exclusion alone ($\EX$)}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
Input & Histories & $xy$ & $xz$ & $xy$ & $xz$\\
\midrule
Distinct, $00$ & $2\,700$ & $452$ & $420$ & $944$ & $824$\\
Distinct, $10$ or $01$ & $56\,700$ & $6\,866$ & $6\,195$ & $13\,222$ & $10\,774$\\
Distinct, $11$ & $1\,587\,600$ & $145\,794$ & $126\,662$ & $262\,848$ & $195\,420$\\
\midrule
Common, $m=2$ & $180$ & $62$ & $8$ & $119$ & $8$\\
Common, $m=3$ & $2\,700$ & $652$ & $112$ & $1\,157$ & $112$\\
\bottomrule
\end{tabular}
\end{table}

Here are precise finite recursions for Table~\ref{tab:counts}.
With $k$ entering lineages the number of possible merger
sequences is
\[
 N_k=\prod_{j=2}^k\binom{j}{2}
       =\frac{k!(k-1)!}{2^{k-1}},
\]
and every sequence has probability $1/N_k$. For a nonempty
set $V$ of lineages let $\mathcal H(V)$ list rooted trees
with multiplicities. For a singleton use its leaf with
multiplicity one. For each unordered bipartition $I,J$ of
$V$ into nonempty sets, take one element $(l,u)$ of
$\mathcal H(I)$ and one $(r,v)$ of $\mathcal H(J)$ and list
\begin{equation}\label{eq:graft}
 \left((l,r),\ \binom{|V|-2}{|I|-1}uv\right).
\end{equation}
The binomial counts the possible interleavings before
the last merger. This proves the recursion by induction.

For each listed tree start at the root with empty exterior.
At a fork with child sets $L,R$, apply~\eqref{eq:cells} if
the fork is a speciation, and then descend into the two
children with exteriors $E\cup R$ and $E\cup L$, carrying
the copy multiplicities as well. At a duplication descend
with $E$ unchanged on both sides. Multiply the resulting
votes by the multiplicity in~\eqref{eq:graft} and sum.
This gives the table. The integer recursion is evaluated
in Lean~\cite{lean}. An independent enumeration of actual
copy choices and triple ancestors gives the same counts.
On the expanded gene trees with the specified roots and tags,
both the tripartition and local support routines of
ASTER~\cite{Z2,aster} give the per-locus counts when only
the four focal species are colored.

Let $g_{ij,r}$ be the first column of votes minus the second
for rule $r$, divided by the history count in the corresponding
distinct row. Define $\beta_{m,r}$ in the same way on the
common rows. For example, $g_{00,\PL}=8/675$. The entries give
\begin{equation}\label{eq:diff}
 \begin{aligned}
 \Delta_r&=g_{11,r}+g_{00,r}-2g_{10,r},\\
 (\Delta_{\PL},\Delta_{\EX})&=(31/132300,1/1764),\\
 (\beta_{2,\PL},\beta_{2,\EX})&=(3/10,37/60),\\
 (\beta_{3,\PL},\beta_{3,\EX})&=(1/5,209/540).
 \end{aligned}
\end{equation}
Both rules give $\Delta_r>0$. The difference compares the
sum for two cherries and two singletons with the sum for
two mixed pairs. A positive $g_{00,r}$ by itself would give
no preference if all blocks were singletons. Conditional on
two births in distinct blocks during the interval of length
$t$, with no other proposals, each pair of blocks is equally
likely.

\subsection{Counting rare histories without truncating the model}

A rare family with many copies can contribute many votes.
To bound the total contribution of such families, we couple
the locus events to a process that counts both accepted and
rejected proposals. Put $R=n(\lambda+\mu)$, where $n$ is
the number of species, and suppose first that $R>0$.
Run a clock forward through the tree from time zero to $H$.
After $j$ proposals give it rate $(j+1)R$. Assign each live
locus a slot among $n(j+1)$ slots. There is room since on any
branch at most $j+1$ copies of a species can be present and
distinct current species branches have disjoint descendant
sets. At a proposal choose a slot uniformly. If active, duplicate
it with probability $\lambda/(\lambda+\mu)$ and lose it
otherwise. Inactive slots have no effect. Advance $j$ in
either case. Split live loci at speciation times as usual.

Each active locus has exactly the required birth and loss
intensities, even after a rejection. If $a$ loci are active, the total hazard of an
accepted event is $a(\lambda+\mu)$ until the active set
changes. Multiplying the exponential holding densities
and the last survival probability gives the joint density of
$K=k$ proposals and their times $0<x_1<\dots<x_k<H$,
\[
 k!R^k\exp\left(-(k+1)RH+R\sum_{i=1}^k x_i\right).
\]
Integration over the ordered simplex gives
\begin{equation}\label{eq:geom}
 p_k(H)=\Pp(K=k)=e^{-RH}(1-e^{-RH})^k .
\end{equation}
The probabilities sum to one, which also rules out explosion.
Conditional on $K=k$ the times are the order statistics of
independent draws of density $R e^{Rx}/(e^{RH}-1)$.
In particular the joint probability of $k$ proposals, all in
a given interval $[x,x+d]\subseteq[0,H]$, is
\begin{equation}\label{eq:window}
 e^{-(k+1)RH}\big(e^{R(x+d)}-e^{Rx}\big)^k.
\end{equation}

On $K=k$ each weight, and the absolute difference of any
two weights on a quartet, is at most $(k+1)^4$. This bounds
both rules since classes are images of copy choices.
Equation~\eqref{eq:geom} thus gives finite moments of every
order. For $z=RH\le 1/32$ we will use
\begin{equation}\label{eq:tail}
 \sum_{k\ge3} p_k(H)(k+1)^4\le512z^3.
\end{equation}
Indeed $p_k(H)\le z^k$ and successive terms of
$z^k(k+1)^4$ have ratio at most $16z$ for $z>0$.

For $k\le2$, conditional on the locus tree, generate the
ordinary coalescent below the species root by thinning a
Poisson clock of rate $M=(3n)^2\kappa_+$. At any time there
are at most $3n$ gene lineages, so each eligible pair can be
chosen with probability equal to its rate divided by $M$,
with the unused probability assigned to a null step. The
clock is independent of the locus proposals. The same
construction works for arbitrary $k$ using rate
$M_k=((k+1)n)^2\kappa_+$. These clocks refer only to
ordinary mergers. The bounded daughter subtrees complete
even on the event of no clock points. Treating a required
daughter merger as rare would change the leading term.

\subsection{Transversals}

Call $Q$ a \emph{transversal} if it meets every block.
Use the same capital letters for the representatives on
such a quartet. Fix a rule $r$ and write $W=W_r$. In this
section $s=2t^3$ and $\kappa_-=\kappa_+=\kappa$.
We claim that on every transversal
\begin{equation}\label{eq:mainmargin}
 \begin{aligned}
 \E[W(\spl{AC}{BD})-W(\spl{AB}{CD})]
      &=\lambda^2\Delta_r t^2+O(t^3),\\
 \E[W(\spl{AC}{BD})-W(\spl{AD}{BC})]
      &=\lambda^2\Delta_r t^2+O(t^3).
 \end{aligned}
\end{equation}
All error constants may depend on the fixed rates.
Call $[s,s+t]$ the middle interval. Outside it the total
duration is $3t^3$. By~\eqref{eq:window} histories with
one or two proposals and any proposal outside the middle
have probability $O(t^3)$. Histories with more proposals
contribute $O(t^3)$ by~\eqref{eq:tail}. Among those with
at most two proposals, an ordinary clock point in the
initial interval of length $s$ costs $O(t^3)$ as well.
In each probability bound with $k\le2$, the copy bound
turns the same estimate into a bound on the score contribution.

Suppose the initial interval has no ordinary clock point.
With no proposal, each block contributes one marked
lineage at the root. An unmarked sister can have joined it.
The marked restriction is uniform over splits.

With one middle proposal, still exclude only initial clock
points. A loss of a mark makes all votes zero.
Otherwise at least three blocks each have one marked
lineage, carrying no conflict with any other lineage.
Permuting these three lineages in the ancestral Kingman
genealogy preserves its law. It cycles the three quartet
weights, so every contrast has mean zero. This remains true
if the affected copies have coalesced below the root. Keep
the whole subtree on their carrier when counting copy choices.
Discarding all ordinary mergers on a one-proposal history
would cost order $t^2$, which is too large here.

On two middle proposals the probability of any ordinary
clock point jointly with the proposals is $O(t^3)$. Suppose
there is none. Unless births occur in distinct blocks,
a mark is missing or the same permutation argument applies.
In particular nested duplications in one block may put
unequal numbers of copies on its different carriers. The
permutation fixes all of them.

For two specified distinct blocks the probability of births
in them, in either order, conditional on the two middle
proposals, is
\[
 2\,\frac{\lambda}{R}\,\frac{\lambda}{2R}
       =\left(\frac{\lambda}{R}\right)^2.
\]
The joint probability of exactly these births and no
ordinary clock point is therefore
$\lambda^2t^2+O(t^3)$ by~\eqref{eq:window}. The conditional
contrasts are the distinct rows of Table~\ref{tab:counts}.
Births in $AC$ or $BD$ favor $\Gr$, with respective effects
$g_{11,r}$ and $g_{00,r}$. Births in $AB$ or $CD$ favor
$\Tr$, each with effect $g_{10,r}$. The pairs $AD$ and $BC$
contribute zero to this comparison. Thus the coefficient
after division by $\lambda^2$ is precisely $\Delta_r$.
Interchanging $B,D$ in the table calculation gives the
comparison with $\Ot$ and proves~\eqref{eq:mainmargin}.

\subsection{Quartets containing a cherry}

If $Q$ contains $h\in\{1,2\}$ complete cherries, let $q$
be its true split and $q'$ either alternative. Then
\begin{equation}\label{eq:cherry}
 \E[W(q)-W(q')]=h(\kappa+\lambda\beta_{2,r})t+O(t^2).
\end{equation}
With no proposals and no initial clock point, the probability
that at least one of the $h$ pairs merges during the middle
interval is $1-e^{-h\kappa t}$. Such a merger forces $q$.
Otherwise the marks at the root are exchangeable after
neutral lineages are omitted. The conditioning event has
probability $1-O(t)$, giving the first term.

With one middle proposal and no ordinary clock point anywhere
below the root, a birth in any specified complete block
has joint probability $\lambda t+O(t^2)$. The common daughter
row for $m=2$ gives the second term. In every other case
with these clock restrictions, a mark is missing or three
ordinary marks can be permuted. In particular the sister
of a lone marked species in a duplicated block stays with
that block in this argument. An ordinary clock point jointly
with one proposal costs $O(t^2)$, and two or more proposals
contribute $O(t^2)$. This proves~\eqref{eq:cherry}.

\subsection{From quartets to the optimum}

On every quartet the split of $\Gr$ strictly beats both
alternatives in expectation for all sufficiently small $t$.
All these inequalities hold simultaneously since the set of
quartets is finite. Distinct binary trees differ on a quartet.
Indeed each edge split of one tree must be compatible with
all those of the other if there is no quartet witness to an
incompatibility. Maximality of the compatible split family
then gives equality of the trees. Summing over quartets
therefore makes $\Gr$ the unique population maximizer.

The independent families have integrable score differences
by~\eqref{eq:geom}. The strong law, simultaneously for the
finite set of competitors, proves the almost sure assertion.
The probability of a unique victory then tends to one by
bounded convergence. This proves the main theorem.

\subsection{Durations in generations}

Even if durations must be whole generations, take $t=1/k$
for a sufficiently large integer $k$ and multiply all durations
by $k^3$. The root branches, cherry stems and cherry tips then
last $2,k^2,1$ generations, respectively. Dividing all rates
by $k^3$ leaves the distribution of the rooted, tagged gene
tree unchanged. This amounts to multiplying the common
effective population size by $k^3$ and rescaling the rates
of duplication and loss.

\section{Recovery on short trees}\label{sec:global}

To prove Theorem~\ref{thm:global} we need to bound the expected
advantage of a wrong split from histories with locus events.
Two or more proposals contribute at most order $H^2$ by
\eqref{eq:geom} and~\eqref{eq:tail}. A single proposal can
have probability of order $H$. We show that a single birth
can favor a wrong split only after we allow ordinary clock
points below the species root, an event of conditional
probability $O(H)$.

\begin{lemma}[One duplication]\label{lem:one}
Fix a quartet and a birth on a specified branch, with no
other locus events. Suppose the ordinary coalescent below
the species root makes no mergers, as realized by requiring
no ordinary clock points. Leave the bounded daughter
genealogy and the ancestral coalescent random. Under either
rule, the expected weight of the true quartet is at least
that of each alternative.
\end{lemma}

\begin{proof}
Let $S$ be the species descending from the birth. One
mother lineage per species and the single completed daughter
$D_*$ enter the root population. The only conflicts there
are between $D_*$ and mothers of species in $S$. If at most
one focal species belongs to $S$, permutation of three
unaffected marks gives equality. Otherwise label the
focal species so that $x,y\in S$ and the true quartet is
$\spl{xy}{zw}$. This is possible since $S$ is a clade.
For three affected species take the resolving pair in the
restricted triple. Compare with $\spl{xz}{yw}$, interchanging
names within pairs as needed.

\smallskip
\noindent\emph{Anchors in the root population.}
A discordant vote anchored there can use only mothers.
Indeed, if a selected copy comes from $D_*$, this lineage
lies in one of the cells in~\eqref{eq:cells}. Every
selected species in $S$ must then occur in the same cell.
A mother of such a species in any other cell would be
separated from $D_*$ by a tested fork. The cell has room
for at most two species. They must be $x,y$ and give the
true split.

There is just one all-mother choice. On a genealogy where
it gives $\spl{xz}{yw}$ and is accepted, the MRCA of the
$x,y$ mothers is a tested speciation. They lie on opposite
sides of the split, so this MRCA has at least three marks
below it. It cannot contain $D_*$, since $D_*$ would conflict
with the mother in the opposite child. The clade at this
MRCA contains $x,y$ and at least one of $z,w$. Thus a
clade excluding $D_*$ contains the $y,z$ mothers or the
$x,w$ mothers.

Whenever the first condition holds, interchange the $y,z$
mothers. Otherwise, if the second holds, interchange the
$x,w$ mothers. The chosen condition survives the swap, and
in the second case the positions of $y,z$ do not move.
This defines an involution on the union of the two events.
It preserves the law of the ranked ancestral tree. It
preserves every tag since the swapped mothers lie together
in a clade excluding $D_*$, and each ancestor of that clade
sees both in the same child. It also preserves acceptance
of the all-mother choice and exchanges the two splits under
comparison. Each ancestral history giving a discordant vote
is therefore matched to one giving at least one true vote.
This works even for $\PL$, since only one discordant choice
was possible.

\smallskip
\noindent\emph{Anchors inside the daughter.}
With two affected marks there is none. With three, an
internal vote requires all three daughter copies. The
outside mark is eligible precisely when it meets the
daughter at a speciation. This test depends only on the
ancestral tree. With four, all four copies must come
from the daughter, since an outside mother joining three
daughter copies would give a duplication at the upper
test. Thus the remaining contribution is the contrast in
a bounded triple or quartet, multiplied by a nonnegative
eligibility indicator independent of that genealogy.

Follow the coalescent in the daughter backwards. Before
the first population containing at least three focal
species, any merger between two marked lineages fixes the
true split. A marked lineage may carry any number of
unmarked attachments. If no such merger has occurred,
at least three distinct marked lineages enter a common
population together. Conditional on the history to that
point, permuting those lineages preserves the law of the
future, including the requirement that \emph{all} lineages
coalesce by the deadline. It permutes the three possible
resolutions transitively, even if a fourth marked lineage
joins later. The conditional contrast on this event is
therefore zero. The forced true resolution on its complement
proves the required inequality. No sampling consistency
under the daughter constraint is needed.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:global}}

Write $R=n(\lambda+\mu)$, $M=(2n)^2\kappa_+$ and $z=RH$.
Take $z\le1/32$ and $2\kappa_-H\le1$. On a specified
quartet let $G$ denote the true weight minus that of an
alternative. With no proposals, the expected contrast
equals $1-e^{-L}$, where $L$ is the quartet's internal
length in coalescent units. Indeed prior to the first
population containing at least three focal species, the
paths carrying pairs of marks give total pair exposure
$L$. The ordinary coalescent restricts to the marks, so
the probability of no marked merger over these paths is
$e^{-L}$. As in Lemma~\ref{lem:one} the remaining contrast
in that case is zero. This argument covers both balanced
and pectinate restrictions.

The internal path contains at least one unrooted internal
edge. Hence $L\ge x=\kappa_-\ell$, with $0<x\le1$ because
$\ell\le2H$. Since $1-e^{-x}\ge x/(1+x)$ and $e^{-z}>1/2$,
\[
 \E[G\one_{\{K=0\}}]\ge e^{-z}(1-e^{-x})>x/4.
\]
For $R=0$ the argument ends here. For $K=1$ use the
ordinary clock of rate $M$. On the event with no point
the contribution is nonnegative by Lemma~\ref{lem:one}.
A loss either erases a mark or leaves a symmetric ancestral
calculation, and an inactive slot does the latter. The
joint probability of one proposal and an ordinary clock
point is at most $z M H$. The absolute contrast is then
at most $16$. Consequently
\begin{align}
 \E G &> x/4-16z M H-81z^2-512z^3 \notag\\
      &\ge x/4-(16RM+97R^2)H^2 .\label{eq:bound}
\end{align}
The last two error terms in the first line use $K=2$
and~\eqref{eq:tail}. We can take
\[
 C=\frac{4(16RM+97R^2)}{\kappa_-}.
\]
All expected comparisons are then strict. Summation and the
strong law as in Section~\ref{sec:main} prove the theorem.

\section{Locating the transition}\label{sec:phase}

The main theorem and Theorem~\ref{thm:global} give different
winners at $s=2t^3$ and $s=t$ for small $t$. To prove that
the winner changes just once, we must compare expected scores
at any two lengths, however close. We couple the two
experiments so that duplications below the added interval
can use the same daughter genealogies.

\subsection{The two comparisons}

Return to the species tree in Figure~\ref{fig:tree},
allowing $0\le s\le t$. We use $s=0$ only as a limiting
experiment with the four blocks meeting simultaneously.
Fix a rule and suppress $r$ from the notation. For one
transversal write
\[
 \begin{aligned}
 F(t,s)&=\E[W(\spl{AB}{CD})-W(\spl{AC}{BD})],\\
 J(t,s)&=\E[W(\spl{AB}{CD})-W(\spl{AD}{BC})].
 \end{aligned}
\]
All transversals give the same comparisons by symmetry
within the cherries. For each of the other quartets the
resolving path has duration at least $t$. Since $H\le3t$
for $t\le1$, the proof of~\eqref{eq:bound} with $x=\kappa t$
gives strictly positive true margins there, uniformly over
this range of $s$ for sufficiently small $t$.

\begin{lemma}[Uniform increments]\label{lem:slope}
For $V=F$ and $V=J$,
\[
 \lim_{t\downarrow0}
 \ \sup_{0\le s<s+d\le t}
 \left|\frac{V(t,s+d)-V(t,s)}{d}
      -2(\kappa+\lambda\beta_3)\right|=0 .
\]
\end{lemma}

\begin{proof}
Let $H=s+t+t^3$ and prepend an interval of duration $d$
on each root branch. Thus the new height is $H+d$. Split
the expectation by proposal count, with $V_k$ denoting
the contribution including its probability. The no-proposal
term is
\[
 V_0(t,s)=e^{-RH}(1-e^{-2\kappa s}).
\]
There are two resolving branches carrying a pair on a
transversal. The derivative in $s$ of this expression tends
uniformly to $2\kappa$.

For $k\ge1$ the mass with $k$ proposals and none in the
added interval is $e^{-Rd}p_k(H)$. On this event use the
same locus history below the interval, including the
same daughter genealogies. All their deadlines relative
to the old tree are unchanged. The newly available
ordinary mergers are dominated by a clock of rate $M_k$.
When it has no points, use the same ancestral Kingman
genealogy as well. This coupling bounds the change between
this part of the new term and the entire old $k$th term,
after division by $d$, by
\begin{equation}\label{eq:carried}
 (k+1)^4 (R+2M_k)p_k(H).
\end{equation}
Here the $R$ accounts for the factor $e^{-Rd}$, while
the $2$ allows both signs on the exceptional event.

The mass with at least one new proposal and $k$ in total is
\[
 b_k=p_k(H+d)-e^{-Rd}p_k(H).
\]
By~\eqref{eq:geom}, factoring the difference of two $k$th
powers gives
\begin{equation}\label{eq:new}
 0\le b_k/d\le R k [R(H+d)]^{k-1}.
\end{equation}
In particular $b_1/d\to R$ uniformly, since
$b_1=e^{-R(2H+d)}(1-e^{-Rd})$.

Conditional on this sole proposal being new, first require
no ordinary clock point below the new root, using the
rate $(3n)^2\kappa$ as in Section~\ref{sec:main}. A birth on
either side has probability $\lambda/R$ per side. On each
side it affects two focal species and the unchosen sister
in that block, giving exactly the common row $m=3$.
A loss destroys the quartet and a miss gives zero mean.
The conditional expected contrast is therefore
$2(\lambda/R)\beta_3$ in the absence of a clock point.
Allowing points changes this by $O(H+d)$ since the scores
are bounded on $K=1$. Thus the contribution from a
single proposal in the added interval to the difference
quotient tends to $2\lambda\beta_3$.

Every term in~\eqref{eq:carried} tends uniformly to zero
and so does $(k+1)^4 b_k/d$ for $k\ge2$. For $R(H+d)\le1/2$,
both are bounded by a fixed polynomial in $k$ times $2^{-k}$.
Dominated convergence for the sum over $k$ proves the assertion.
\end{proof}

\subsection{Crossing and ordering}

Set $b=2(\kappa+\lambda\beta_3)>0$. For small $t$ all
secant slopes of $F$ and $J$ on $[0,t]$ lie between $b/2$
and $2b$. Both functions are continuous and strictly
increasing. Exchanging $B$ and $D$ gives $J(t,0)=0$, so
the other mixed arrangement loses to the true one at every
positive $s$. By~\eqref{eq:mainmargin},
\[
 F(t,2t^3)=-\lambda^2\Delta t^2+O(t^3)<0 .
\]
The lower bound on slopes gives $F(t,t)>0$. There is
a unique zero $s_r(t)$, and applying Lemma~\ref{lem:slope}
between $2t^3$ and this zero yields
\[
 s_r(t)=2t^3+
     \frac{\lambda^2\Delta_r t^2+O(t^3)}
          {2(\kappa+\lambda\beta_{3,r})+o(1)}.
\]
Equation~\eqref{eq:diff} gives
$\Delta_{\PL}<\Delta_{\EX}$ and
$\Delta_{\PL}\beta_{3,\EX}<\Delta_{\EX}\beta_{3,\PL}$.
Cross multiplication gives $U_{\PL}<U_{\EX}$ for every
positive $\lambda,\kappa$, proving the strict ordering
of the critical lengths for small $t$.

\subsection{At and away from equality}

Below the crossing, the grouped split beats the true
split, which beats the other mixed split. Above it, the
true split wins both comparisons. Along with the strict
margins on quartets containing cherries, this proves the
strict cases by the argument of Section~\ref{sec:main}.

At equality, any tree losing a cherry loses a quartet
containing that cherry. Indeed two species form a cherry
precisely when every quartet containing them pairs them.
Among trees retaining both cherries there are just the
three arrangements of the blocks. The other mixed tree
loses every transversal to either leader. Hence precisely
$\Tr,\Gr$ tie, and all other trees eventually lose almost
surely.

In one family put $X=L_r(\Tr)-L_r(\Gr)$. Its mean is zero
and its second moment is finite by~\eqref{eq:geom}.
Its variance is positive. On the event $K=0$, of positive
probability, each transversal has conditional mean contrast
$1-e^{-2\kappa s}$. All other quartets cancel between the
two trees, so
\[
 \E[X\mid K=0]=4(1-e^{-2\kappa s})>0.
\]
Thus $X$ cannot vanish almost surely. Here it matters that
$K$ is the same proposal count on every quartet of the
family. By the central limit theorem for the
independent \emph{families}, the sum has each strict sign
with limiting probability $1/2$. The probability of a sample
tie tends to zero, since the limiting normal law has no
atom at zero. This proves Theorem~\ref{thm:phase}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

A duplication tag answers a question about all the descendants
of a fork. A vote concerns four selected gene copies. In the example
of Section~\ref{sec:main}, the mother copy from $x'$ and
the daughter copy from $x$ justify a duplication tag even
though the vote uses no copy from $x'$. The tag is correct.
It is the resulting selection of votes that favors the wrong
split. Adding independent families concentrates the scores
around that preference.

Counting an equivalence class once lowers the critical
length in Theorem~\ref{thm:phase}. It still leaves an interval
of positive lengths on which both rules fail. Theorem~\ref{thm:global}
gives a guarantee in terms of the true branch durations.
These durations describe the history of the species. The
theorem gives no test based on the observed votes alone.
Its constant is uniform over tree shapes for fixed $n$ and
rate bounds, and the proof uses small $H$ to control histories
with several duplications.

\subsection{Open questions and promising directions}

Can one retain the information in duplicated families while
preventing an omitted sister from changing a vote? One could
recompute the tags after restricting the gene and locus trees
to the four focal species. This would remove the conflict with
$x'$ above. A proof of consistency would still have to account
for the effect of the omitted lineages on the bounded daughter
genealogy. The consistency of counting every choice
\cite[Theorem~5.1]{ME}, \cite[Theorem~4]{HLR} gives a point
of comparison for a rule that retains only some choices.

How few species suffice for failure with a common population
size and contemporaneous tips? On four terminal branches of
equal duration the distinct-birth calculation has only the
$00$ row of Table~\ref{tab:counts}. Its contributions cancel
when summed over pairs of branches. With five species a
quartet can omit only one sister. Deciding whether fewer than
six species suffice requires controlling histories beyond the
interaction in~\eqref{eq:diff}. The decomposition by proposal
count gives one way to isolate those histories.

\subsection{AI usage}

Generative AI contributed extensively to the literature
search, the construction of the common-population example,
the recovery and transition proofs, the exposition, the Lean
formalization and the computational tests. Separate automated
reviews examined the arguments and the correspondence with
the formal statements. No human verification of the proofs
is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{LocusQuartets}~\cite{lean} represents
unrooted trees by maximal compatible families of splits.
It counts copy choices and anchor classes on ranked genealogies
and verifies Table~\ref{tab:counts} by integer recursion.
From probability laws for the quartet score differences
conditional on the proposal count it derives the leading
limits in~\eqref{eq:mainmargin} and~\eqref{eq:cherry}, the
unique wrong optimum and the sample convergence. The text
gives the remainder estimates.

For Theorem~\ref{thm:global} the library proves the single-birth
inequality, the comparison inside a bounded daughter and the
quadratic bound. For this theorem and the main theorem there
are versions starting from tagged trees with specified laws on
the events used in the proofs. For Theorem~\ref{thm:phase}
the inputs include the law under extension of the root
branches and symmetry at zero. Lean proves the crossing and
its uniqueness, the ordering of the thresholds and the limiting
probabilities at equality. Positivity of the variance uses a
single no-proposal event shared by all quartets of a family.

The library gives joint examples of the specified score laws.
Such examples need not come from tagged genealogies.
The article derives the required laws from DLCoal. The
construction of the full continuous-time process with
arbitrarily nested duplications and the comparison with the
native ASTER code lie outside Lean. The Hexagon source
archive maps the results to formal statements in
\texttt{anc/CLAIM\_MAP.md}.

\end{document}